\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage[unicode,breaklinks,hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={A practical all-time bound for a three-block Aluthge transition},pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 1; 4 November 2026; provisional candidate result}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\kn}[1]{\norm{#1}_{K^{-1}}}
\newcommand{\Zref}{Z_{\mathrm{ref}}}
\newcommand{\up}{\operatorname{up}}
\newcommand{\T}{\mathcal T}
\newcommand{\suppname}{\nolinkurl{ALUTHGE_PRACTICAL_CERTIFICATE_SUPPORT_VERSION_1.zip}}
\PaperTitle{A practical all-time bound for a three-block Aluthge transition}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{4 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We give an evaluated candidate error bound for ordinary half-Aluthge iteration
on three Jordan blocks of sizes $(1,1,2)$ joined by entries $1/128$.
In a specified moving triangular gauge, the Frobenius distance between the
scaled discrete orbit and its entrance-normalized bidiagonal reference is
at most $21/100$ at every integer time $m\ge128$.
The finite part checks all 65,409 integers through $65,536$ with ball arithmetic.
The infinite part uses explicit ratio envelopes and logarithmic non-expansion:
a checked entry condition and uniform local remainder bounds prevent the orbit
from leaving a fixed chart and make the accumulated defect summable.
The reference entrance error, matrix square-root enclosure and coefficient
remainder are included in the argument. A small exact-rational checker verifies
the final conditional tail inequalities; it does not replace the finite orbit
computation or the analytic proof. The result concerns this fixed instance,
not an input box or a new general transition theorem.
\end{abstract}
\PaperAssuranceStatus{The result is a provisional candidate, supported by the
written proof and rigorous ball-enclosure calculations with a stated arithmetic
trust base. A clean internal reproduction and exact-rational tail checks pass.
Claude's adversarial review and focused readback found no load-bearing
mathematical defect within their examined scope; the resulting wording and
reproduction repairs are implemented here.
No human mathematical examination or formal verification of the complete
argument is recorded; the remaining analytic and implementation trust
assumptions keep the result provisional.}
\section{Introduction}
The iterated Aluthge transform converges for every complex matrix
\cite{APS}. Convergence does not by itself provide a useful numerical error
bound during the merger of weakly joined Jordan blocks. The companion
transition and finite-chain papers \cite{Quantitative,FiniteChain} give
candidate asymptotic comparison results and terminating constructions of
constants. They do not evaluate a practical all-future certificate for the
specific joins considered here.

This note supplies that evaluated example. Starting from the exact rational
matrix in Section~\ref{sec:statement}, we compare its triangular-gauge orbit
with an exactly specified reference at every integer time from 128 onward.
A finite computation ends at $M=65,536$; an explicit analytic tail begins
there. The contribution is the numerical guarantee together with an inspectable
bridge between those two parts. Neither ball arithmetic nor validated Taylor
integration is new; see Johansson \cite{Arb} and the validated-dynamics methods
illustrated by Kapela, Mrozek, Wilczak and Zgliczy\'nski \cite{CAPD}.
The latter software is background context and is not used in our computation.

The main obstacle is the unbounded future. Simply extending a numerical run
cannot settle it, and forwarding a growing interval box can destroy accuracy.
Instead, logarithmic coordinates for the positive reference are non-expansive.
We recenter its validated integration while adding a scalar error radius.
For the actual orbit, higher entries divided by products of first links have
explicit decay envelopes. A simultaneous first-exit argument keeps both the
ratios and first links in a chart on which the local defect has been bounded.
Summing the defect then costs no waiting-time factor.
The finite cutoff is taken while the reference is still moving appreciably
toward its final equilibrium; the tail does not assume equilibrium at that cut.

The intended reader knows matrix norms and polar/Cholesky decompositions,
finite-dimensional ODE theory, Taylor and Cauchy bounds, and the enclosure
meaning of interval arithmetic. Sections~\ref{sec:reference}--\ref{sec:chart}
justify the finite numerical premises. Section~\ref{sec:tail} proves their
all-future consequence, and Section~\ref{sec:computation} identifies the exact
computational checks and their limits. The needed instance arguments are
written out; the unevaluated smallness threshold of a general companion theorem
is not used to assert that $1/128$ is sufficiently small.

\section{The fixed problem and result}\label{sec:statement}
For an invertible matrix $A=U|A|$ in polar form, the ordinary Aluthge transform
(the usual weight $1/2$ case, called half-Aluthge here) is
$\Delta(A)=|A|^{1/2}U|A|^{1/2}$.
For a strictly upper triangular real $4\times4$ matrix $N$, define
\begin{equation}\label{eq:map}
 \T(N)=RNR^{-1},\qquad
 R^T R=\bigl((I+N)^T(I+N)\bigr)^{1/2},
\end{equation}
where $R$ is upper triangular with positive diagonal. Set
\begin{equation}\label{eq:initial}
 N_0=\begin{pmatrix}
 0&1/128&0&0\\0&0&1/128&0\\0&0&0&1\\0&0&0&0
 \end{pmatrix},\qquad N_m=\T^m(N_0).
\end{equation}
Thus $I+N_0$ has Jordan blocks of sizes $(1,1,2)$ before the two joins
are inserted. All norms on matrices below are Frobenius norms unless stated
otherwise. For vectors use
\begin{equation}\label{eq:K}
 K=\begin{pmatrix}1&-1/2&0\\-1/2&1&-1/2\\0&-1/2&1\end{pmatrix},\quad
 K^{-1}=\begin{pmatrix}3/2&1&1/2\\1&2&1\\1/2&1&3/2\end{pmatrix},\quad
 \kn{w}^2=w^T K^{-1}w.
\end{equation}
The eigenvalues of $K$ lie strictly between $1/4$ and $2$, and
$|w_i|\le\kn{w}$ because $K_{ii}=1$.

Let $v=(v_1,v_2,v_3)$ be the positive entire solution
\begin{equation}\label{eq:LV}
 v_i'=v_i(1-(Kv)_i)
\end{equation}
in this three-component Lotka--Volterra (LV) system, with past normalization
as $\tau\to-\infty$,
\begin{equation}\label{eq:entrance}
 v_1\sim2^{-16}e^\tau,\qquad
 v_2\sim2^{-17}e^{3\tau/2},\qquad v_3\longrightarrow1.
\end{equation}
Section~\ref{sec:reference} constructs this solution and proves uniqueness
within the positive class. Define $\Zref(\tau)$ to be strictly upper
bidiagonal, with first links $2\sqrt{v_i(\tau)}$ and all higher entries zero.
The first-link entrances are therefore $1/128$, $(1/128)/\sqrt2$, and the
past internal link $2$. This is the companion normalization
\cite[Section 2]{FiniteChain}, specialized to the present blocks.
The term entrance refers to these prescribed leading terms in the past.

\begin{theorem}[Fixed-instance candidate bound]\label{thm:main}
For \eqref{eq:map}--\eqref{eq:entrance},
\begin{equation}\label{eq:claim}
 \sup_{m\in\mathbb Z,\ m\ge128}
 \norm{\sqrt m\,N_m-\Zref(\log m)}_F\le\frac{21}{100}<\frac14.
\end{equation}
The supporting argument uses the ball-computed finite premises stated in
Sections~\ref{sec:chart} and \ref{sec:computation}, with the arithmetic and
implementation assumptions made explicit there.
\end{theorem}

The gauge in \eqref{eq:map} is essential to the comparison. To see its relation
to ordinary half-Aluthge iteration, put $A=I+N$, $P=|A|$, $H=P^{1/2}$ and
$V=HR^{-1}$. Then $V$ is orthogonal, and
\begin{equation}\label{eq:gauge}
 \Delta(A)=HAH^{-1}=V(RAR^{-1})V^T.
\end{equation}
Orthogonal equivariance continues this identity at every step. No norm of an
accumulated conjugator occurs in \eqref{eq:claim}. The result does not assert a
comparison in a fixed original basis.

The computation certifies all integers $128\le m\le M=65,536$. For the tail
write $Q=M+1=65,537$ and, with $q=m+1$, set
\begin{equation}\label{eq:tailcoords}
 \begin{gathered}
 Z_q=\sqrt q\,N_{q-1},\qquad t=q^{-1/2},\\
 (Z_{12},Z_{23},Z_{34})=(x,y,z),\qquad
 (Z_{13},Z_{24},Z_{14})=(axy,byz,cxyz).
 \end{gathered}
\end{equation}
The reference at this scale is $\Zref(\log q)$. Distinguishing $q$ from $m$
is part of the proof, not a harmless change in notation.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule Symbol & Meaning\\
\midrule
$x,y,z$; $w_i=Z_{i,i+1}^2/4$ & actual scaled first links; normalized squares\\
$v_i$ & normalized squared reference links\\
$a,b,c$ & higher entries divided by their first-link path products\\
$U,V,W$ & $Z_{13}^2,Z_{24}^2,Z_{14}^2$\\
$\up(S)$, for symmetric $S$ & strict upper part and half the diagonal\\
$e_q$ & logarithmic $K^{-1}$-distance of actual and reference squares\\
\bottomrule
\end{tabular}
\end{center}
\section{Enclosing the reference}\label{sec:reference}
The box $0<v<(3,4,3)$ is forward invariant for \eqref{eq:LV}: on an upper
face its component of $1-Kv$ is nonpositive, and positivity is preserved by
the multiplicative equations. We first bound the error of initializing far in
the past; an arbitrary floating ODE start would not define the desired reference.

\begin{lemma}[Entrance enclosure]\label{lem:entrance}
Put $h_1=2^{-16}e^\tau$, $h_2=2^{-17}e^{3\tau/2}$ and $z_0=v_3-1$.
Throughout the early interval where
$h_2\le1/4$, $h_1+h_2/3<\log2$ and $2h_2/3<\log2$, the normalized reference
exists uniquely and satisfies
\begin{equation}\label{eq:entrancebounds}
 \begin{gathered}
 h_1e^{-2h_1}\le v_1\le h_1e^{2h_2/3},\qquad
 h_2e^{-4h_2/3}\le v_2\le h_2e^{h_1+h_2/3},\\
 0\le z_0\le h_2.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Start at a finite early cutoff with $(v_1,v_2,v_3)=(h_1,h_2,1)$.
Under the provisional bounds $v_1\le2h_1$, $v_2\le2h_2$, $0\le z_0\le h_2$,
\[
 z_0'=-z_0-z_0^2+(1+z_0)v_2/2\le-z_0+(1+h_2)h_2.
\]
Convolving with $e^{-(\tau-s)}$ gives
$z_0\le(1+h_2)h_2/(5/2)\le h_2/2$.
The identities
\[
 (\log(v_1/h_1))'=-v_1+v_2/2,\qquad
 (\log(v_2/h_2))'=-v_2+v_1/2+z_0/2
\]
and integration of the exponential majorants give \eqref{eq:entrancebounds}.
The strict conditions improve the provisional upper bounds, so a first exit
is impossible. The invariant box and bounded polynomial derivatives give
compactness of the cutoff solutions on every bounded time interval.
A diagonal subsequence constructs an entire solution. The lower bounds imply
positivity and the required past limits; multiplicative evolution preserves
positivity forward.

For uniqueness write $u=\log v$. For two positive solutions $u,w$,
\begin{equation}\label{eq:nonexpansion}
 \frac12\frac{d}{d\tau}\kn{u-w}^2
 =-\sum_i(u_i-w_i)(e^{u_i}-e^{w_i})\le0.
\end{equation}
The past logarithmic difference of two normalized references tends to zero.
Non-expansion therefore forces equality at every finite time.
\end{proof}

At $\tau_s=-20\log2$, $h_1=2^{-36}$ and $h_2=2^{-47}$.
The logarithmic difference from $(h_1,h_2,1)$ is componentwise at most
\[
 b_1=\max(2h_1,2h_2/3),\quad
 b_2=\max(4h_2/3,h_1+h_2/3),\quad b_3=h_2.
\]
Using the positive entries of $K^{-1}$ gives initial radius
$\sqrt{b^T K^{-1}b}<5.042\cdot10^{-11}$.

For completeness, the validated integration uses the polynomial Taylor
recurrence, with $c_0=v$,
\begin{equation}\label{eq:LVtaylor}
 c_{j+1,i}=\frac{c_{j,i}-\sum_{a+b=j}c_{a,i}(Kc_b)_i}{j+1}.
\end{equation}
In the invariant box the absolute logarithmic rates are at most $4$.
A step of length $h\ge0$ therefore stays in $v_i e^{[-4h,4h]}$.
Evaluating $c_p$ on this tube bounds the Lagrange remainder for a Taylor
polynomial through degree $p-1$. After a step, the dyadic midpoint is the new
center; the endpoint ball is converted to an added logarithmic metric radius.
Identity \eqref{eq:nonexpansion} prevents amplification of the carried radius.
Each center is checked positive and inside the invariant box. The exact flow,
not every point of the enclosing tube, must stay in that box. Exact logarithmic
time increments are enclosed by balls. Order 14 is used from $\tau_s$ to
$\log128$ in 512 steps, and order 6 at subsequent integer knots.

\section{Enclosing the discrete matrix step}\label{sec:matrix}
Write $A_0=I+N$, $G=A_0^T A_0$ and $P=G^{1/2}$.
The matrix $G$ is symmetric positive definite (SPD).
Strict upper triangularity gives
$A_0^{-1}=I-N+N^2-N^3$ and hence the computable bound
\[
 \lambda_{\min}(P)^{-1}=\norm{A_0^{-1}}_2
 \le\sqrt{\norm{A_0^{-1}}_1\norm{A_0^{-1}}_\infty}.
\]
The inverse bound is a caller hypothesis of the root-enclosure routine.

A midpoint Newton iteration supplies a symmetric dyadic approximation $S$ to
$P$. We require a positive Gershgorin lower bound for $S$; Newton convergence
alone is not trusted. The residual identity
\begin{equation}\label{eq:sylvester}
 P(P-S)+(P-S)S=G-S^2
\end{equation}
gives
\begin{equation}\label{eq:rootbound}
 \norm{P-S}_F\le
 \frac{\norm{G-S^2}_F}{\lambda_{\min}(P)+\lambda_{\min}(S)}.
\end{equation}
Indeed, the Sylvester operator in \eqref{eq:sylvester} is positive definite
on matrices with the Frobenius inner product, with lower bound equal to the
sum of the two smallest eigenvalues. The residual is evaluated on the full
input ball. Adding the resulting radius to every entry encloses $P$.
Interval Cholesky with checked positive pivots encloses $R$, and triangular
right substitution in $\T(N)R=RN$ encloses the next iterate. Diagonal and
lower entries vanish structurally. Every output must be finite.

Thus each successful step has a proof independent of the quality of the
approximate Newton solve. The helper does not certify the positive square root
of an arbitrary input matrix: the SPD property and inverse bound come from
$A_0=I+N$ above. The saved program checks these contracts at the stated scope.

Unlike the reference integration, this actual-orbit calculation propagates a
matrix ball directly; no non-expansion estimate is proved for its interval
coordinates. Wrapping can therefore amplify its radius severely. The certificate
uses 8192-bit precision, with final maximum entry radius below
$5.18\cdot10^{-885}$ at $M$. Compared with a rounding scale
$2^{-8192}\approx10^{-2466}$, the ratio of these scales is of order $10^{1582}$.
This is an implementation observation, not a propagation bound used in the
proof. Sufficiency comes from checked enclosures at every step and the final
error predicates, not from an assumed stability factor. The precision is not
claimed minimal. At 2048 bits the computation fails closed: Claude's explicit
pilot probe stopped at step 17,853 at an uncertified Cholesky pivot; a separate
run of the finite-window program at its own 2048-bit default, extended to
20,000 steps, stopped at $m=17,801$ when the error predicate failed. Neither
returned a false certificate. The finite-window program's defaults are
2048 bits and 16,384 steps; the full reproduction driver explicitly passes
8192 bits and 65,536 steps.

\section{Uniform local bounds on the tail chart}\label{sec:chart}
The chart for \eqref{eq:tailcoords} is
\begin{equation}\label{eq:chart}
 \begin{gathered}
 \frac52\le x,z\le\frac{15}4,\quad
 3\le y\le\frac{17}4,\quad
 |a|,|b|\le\frac1{100},\\
 |c|\le\frac1{1000},\qquad 0\le t\le\frac1{256}.
 \end{gathered}
\end{equation}
No assertion that the orbit stays here is made yet. This section gives bounds
conditional on membership; Section~\ref{sec:tail} proves membership.

\subsection{Exact coefficients and the cancellation}
Let $R(t)$ be the upper Cholesky factor of
$P(t)=((I+tZ)^T(I+tZ))^{1/2}$, let $B(t)=R(t)^{-1}$, and
$Y(t)=R(t)ZB(t)$. Subscripts denote coefficients of $t$.
With $P_0=R_0=B_0=I$, $G_1=Z+Z^T$, $G_2=Z^TZ$, and $G_k=0$ for $k>2$,
coefficient comparison gives
\begin{align}\label{eq:series}
 P_k&=\tfrac12\left(G_k-\sum_{1\le j<k}P_jP_{k-j}\right),\\
 R_k&=\up\left(P_k-\sum_{1\le j<k}R_j^TR_{k-j}\right),\nonumber\\
 B_k&=-\sum_{1\le j\le k}R_jB_{k-j},\qquad
 Y_k=\sum_{0\le j\le k}R_jZB_{k-j}.\nonumber
\end{align}
Here $\up$ takes the strict upper part and half the diagonal of a symmetric
matrix. In particular $R_1=Z/2$, its diagonal vanishes, and $Y_1=[Z/2,Z]=0$.
This proves the zero linear coefficients throughout the chart, not merely at
a collection of test points.

For a higher entry $j-i\ge2$, its next ratio is exactly
\begin{equation}\label{eq:ratiomap}
 (1+t^2)^{-(j-i-1)/2}
 \frac{Y_{ij}(t)}{\prod_{i\le h<j}Z_{h,h+1}}
 \frac{R_{jj}(t)}{R_{ii}(t)}.
\end{equation}
The diagonal ratio follows by telescoping the next first links
$\sqrt{1+t^2}Z_{h,h+1}R_{hh}/R_{h+1,h+1}$.
The squared-link logarithmic increment is
\begin{equation}\label{eq:g}
 g_i(t)=\log(1+t^2)+2(\log R_{ii}(t)-\log R_{i+1,i+1}(t)).
\end{equation}
It has zero constant and linear coefficients. The ratios have constant
coefficients $a,b,c$ and zero linear coefficients. Their quadratic coefficients
are
\begin{align}\label{eq:ratiofield}
 F_a={}&-\left(\tfrac12+\tfrac{x^2+y^2}{8}\right)a
       +\tfrac{z^2b}{8}-\tfrac{y^2z^2bc}{8},\\
 F_b={}&\tfrac{x^2a}{8}-\left(\tfrac12+\tfrac{y^2+z^2}{8}\right)b
       -\tfrac{x^2y^2ac}{8},\nonumber\\
 F_c={}&-\left(1+\tfrac{x^2+z^2}{8}\right)c-\tfrac{y^2ab}{4}
       -\tfrac{c(x^2y^2a^2+y^2z^2b^2)}8.\nonumber
\end{align}
The first two cubic sources at $a=b=c=0$ are
$(x^2+y^2-z^2)/16$ and $(-x^2+y^2+z^2)/16$; the third vanishes.
Their summed absolute value is
$\max(y^2,|x^2-z^2|)/8$. Collecting these coefficients before interval
evaluation preserves cancellation that a wide uncollected expression can lose.
The exact sparse-rational coefficients through degree 4 and a separate ball
representation are retained in the support.
These are exact polynomial identities. Appendix~\ref{app:coefficients}
derives the quadratic terms from compact formulas for $R_2,B_2,Y_2$, obtains
the forcing vector from the diagonal, and supplies the short cubic-source
calculation. The retained exact coefficients and separate-representation check
are identified there.

\subsection{Analytic tail and the finite chart calculation}
The chart gives $\norm{Z}_F<7$: its squared upper bound is
\[
 \frac{739}{16}+2\left(\frac{255}{1600}\right)^2
 +\left(\frac{3825}{64000}\right)^2<49.
\]
For complex $|t|\le r=1/56$, the Gram displacement has norm at most
$2r\cdot7+r^2\cdot49=17/64$. The binomial root series therefore gives
\[
 \norm{P(t)-I}_F\le1-\sqrt{47}/8<3/20.
\]
For complex symmetric matrices, $\norm{\up(S)}_F\le\norm{S}_F/\sqrt2$.
The map $E\mapsto\up(P-I-E^TE)$ contracts the ball $\norm E_F\le1/4$:
its image norm is at most $(3/20+1/16)/\sqrt2<1/4$ and its Lipschitz
constant at most $\sqrt2/4<1$. It supplies the analytic Cholesky branch
$R=I+E$, with $\norm R_2\le5/4$ and $\norm{R^{-1}}_2\le4/3$.
All inequalities have strict slack, so analyticity holds on a neighborhood of
the circle used in Cauchy's estimate.
For real $t$ in \eqref{eq:chart}, the binomial series is the SPD square root,
and the fixed point is real with diagonal at least $3/4$. Uniqueness of the
positive Cholesky factor therefore identifies this analytic branch with the
factor in the actual map \eqref{eq:map}.

On that circle \eqref{eq:g} has absolute bound $3/2$ per component:
$4\log(4/3)+r^2/(1-r^2)<3/2$ suffices.
Each ratio in \eqref{eq:ratiomap} has absolute bound 12. In fact
$\norm Y_F\le35/3$, the diagonal ratio is at most $5/3$, the input path
product is at least $15/2$, and the remaining scalar factor is less than 2;
their product is less than 12. For a scalar series with circle bound $H$,
coefficients have bounds $H/r^k$ and the tail after degree $D$ is at most
\begin{equation}\label{eq:cauchy}
 H\frac{(t/r)^{D+1}}{1-t/r}.
\end{equation}

The finite calculation uses $D=32$ on every one of the $8^3=512$ equal closed
subboxes of the first-link box, with the full ratio intervals on each subbox.
Degrees 3 and 4 are collected exactly; later coefficient bounds come from
\eqref{eq:series} and are capped by Cauchy's bound. The $t^3$-normalized
remainder is evaluated at $t=1/256$. Its powers of $t$ are nonnegative, so
this covers every smaller $t$, including the limit at zero. The computed
bounds are below $2.448$, $0.06310$ and $2.146$, respectively, proving the
following finite-computation premise under the stated enclosure contract:
\begin{align}\label{eq:remainders}
 |a^+-a-t^2F_a|+|b^+-b-t^2F_b|&\le C_s t^3,& C_s&=5/2,\\
 |c^+-c-t^2F_c|&\le C_c t^3,& C_c&=1/15,\nonumber\\
 \kn{g-t^2g_2}&\le C_R t^3,& C_R&=11/5.\nonumber
\end{align}
These are whole-chart bounds. Direct-map tests at selected points are
supplemental controls, not the reason for uniform coverage.
The constants here and below are conservative enlargements retained from the
checked certificate; sharpness of $12$, $24$, $45$ or $175$ is not asserted.

\section{From a checked entry to all future times}\label{sec:tail}
We now prove the finite-to-infinite implication. This is the part that a saved
finite-window PASS flag cannot establish by itself. Let $M=65,536$ and
$Q=M+1$. Assume the chart remainder premise \eqref{eq:remainders} and the
following entry premises at $Q$:
\begin{align}\label{eq:entrypremises}
 e_Q&:=\kn{\log(Z_{i,i+1}^2/4)-\log v(\log Q)}\le1/1000,\\
 s_Q&:=|a_Q|+|b_Q|\le1/250,\qquad |c_Q|\le1/400000,\nonumber\\
 v(\log Q)&\in[2,21/10]\times[14/5,29/10]\times[11/5,23/10].\nonumber
\end{align}
The vector notation in the first line ranges over $i=1,2,3$.
Section~\ref{sec:computation} verifies these premises with the same reference
as in \eqref{eq:entrance}.
The proof below uses these coarse rational predicates and the exact-rational
tail check. The sharper ball composition reported in Section~\ref{sec:computation}
is a supplementary sufficient route, not an additional premise of this proof.

\subsection{Decay of higher entries}
While the chart holds, the Euler diagonal factors for \eqref{eq:ratiofield}
are nonnegative: these are the coefficients multiplying $a,b,c$ in the
quadratic update. The first two diagonal magnitudes are at most $289/64<5$;
the third is at most $1+225/64+65025/10240000<5<Q$.
For the pair's one-norm estimate, sum each diagonal coefficient and the
absolute off-diagonal coefficient in its column. The resulting drift is
at most $-1/2-y^2/8\le-13/8$.
The mixed $c$ term costs at most $65025/(2048\cdot1000)<1/8$.
Consequently, with $s_q=|a_q|+|b_q|$,
\begin{align}\label{eq:ratioineq}
 s_{q+1}&\le(1-3/(2q))s_q+(5/2)q^{-3/2},\\
 |c_{q+1}|&\le(1-5/(2q))|c_q|+(6/5)s_q^2/q+(1/15)q^{-3/2}.\nonumber
\end{align}
For the second line use $1+(x^2+z^2)/8\ge41/16>5/2$ and
$y^2|ab|/4\le(289/256)s_q^2<(6/5)s_q^2$; the remaining diagonal cubic
terms have favorable sign.

The envelopes
\begin{equation}\label{eq:envelopes}
 \begin{gathered}
 s_q\le\frac{A_*}{\sqrt q},\qquad
 |c_q|\le\frac{B_*}{\sqrt q}+\frac{D_*}{q},\\
 A_*=5/2,\qquad B_*=1/30,\qquad D_*=5
 \end{gathered}
\end{equation}
follow by induction from \eqref{eq:entrypremises}. Their coefficient identities
are
\[
 (3/2-1/2)A_*=5/2,\quad(5/2-1/2)B_*=1/15,\quad
 (5/2-1)D_*=(6/5)A_*^2.
\]
Use $(1+1/q)^{-\nu}\ge1-\nu/q$ for $\nu=1/2,1$ to compare the next
knot. Entry holds because $(1/250)^2Q<A_*^2$ and $1/400000<D_*/Q$.
At $Q$, and hence later, the envelopes are strictly below the chart's ratio
limits. With path bounds $p_*=255/16$ and $r_*=3825/64$,
\begin{equation}\label{eq:highenergy}
 \begin{gathered}
 \norm{(Z_q)_{\mathrm{hi}}}_F^2\le\frac{L_*}{q}+\frac{J_*}{q^2},\\
 L_*=\frac{13070025}{8192},\qquad J_*=\frac{365765625}{2048},
 \end{gathered}
\end{equation}
where $L_*=p_*^2A_*^2+2r_*^2B_*^2$ and $J_*=2r_*^2D_*^2$.

\subsection{First-link defects and non-expansion}
Put $w_i=Z_{i,i+1}^2/4$. The quadratic coefficient in \eqref{eq:g} is
\begin{equation}\label{eq:forcing}
 g_2=\mathbf1-Kw+\phi,\qquad
 \phi=(-U-W+V,-U-V,U-V-W)/8,
\end{equation}
where $U=Z_{13}^2$, $V=Z_{24}^2$, $W=Z_{14}^2$.
Each coefficient column of $(U,V,W)$ has squared $K^{-1}$-norm $1/16$.
Thus $\kn\phi\le(U+V+W)/4$; we retain the weaker bound
$\kn\phi\le\norm{Z_{\mathrm{hi}}}_F^2$.
On the chart $|\mathbf1-Kw|$ is componentwise at most $(2,3,2)$,
whose metric bound has square 58, and the higher energy is below 1.
In particular $\kn{g_2}<9<24$.

Let $h_q=\log(1+1/q)$. The exact LV flow from an actual chart point stays in
the larger invariant box $(0,(9/2,6,9/2))$.
There the absolute logarithmic rates are bounded by $(4,11/2,4)$, and
$|v'|$ by $(18,33,18)$. For $u=\log v$,
$u''=-Kv'$ gives $\kn{u''}\le\sqrt{2\cdot1737}<60$.
The second-order Taylor remainder contribution is therefore below $30h_q^2$;
we use the larger
$45h_q^2$. Since $t^2-h_q\le t^4/2$, rewriting
$t^2g_2-h_q(\mathbf1-Kw)=(t^2-h_q)g_2+h_q\phi$ gives a local defect
\begin{equation}\label{eq:defect}
 d_q\le h_q\norm{(Z_q)_{\mathrm{hi}}}_F^2+C_R q^{-3/2}+57q^{-2}.
\end{equation}
The constant 57 includes $45+24/2$. No division by a small first link is used
in this flow estimate.

By \eqref{eq:nonexpansion}, exact flow does not amplify previous log-distance.
Summing \eqref{eq:defect} and using integral bounds for the tails of
$q^{-3/2},q^{-2},q^{-3}$ gives, at every later knot while the chart holds,
\begin{align}\label{eq:E}
 e_q\le E_*&:=\frac1{1000}+\frac{L_*}{M}+\frac{J_*}{2M^2}
                 +\frac{2C_R}{\sqrt M}+\frac{57}{M}\\
 &=\frac{95487881187477}{2199023255552000}<\frac1{20}.\nonumber
\end{align}
This conservative rational barrier is about $0.043423$.
Using the sharper computed $e_Q$ gives a smaller bound, below $0.042536$.

\subsection{The simultaneous first-exit argument}
The entry reference box in \eqref{eq:entrypremises} gives logarithmic rates at
least $(3/10,1/5,1/10)>0$.
The LV field is cooperative on the positive orthant. Its time derivative
satisfies a Metzler variational equation, so positivity of that derivative is
preserved. Each reference coordinate is therefore bounded below by its entry
value and above by $(3,4,3)$ for all subsequent times.
The equilibrium is $v_*=K^{-1}\mathbf1=(3,4,3)$, with associated links
$(2\sqrt3,4,2\sqrt3)$. At the cutoff the enclosed reference is near
$(2.03,2.87,2.25)$, so this argument controls a moving reference.

Because $|u_i|\le\kn u$, a log-distance below $1/20$ changes a first link
by a factor between $e^{-1/40}$ and $e^{1/40}$. The elementary bounds
$e^{-1/40}\ge39/40$, $e^{1/40}\le40/39$ give the strict componentwise barriers
\begin{align}\label{eq:barriers}
 4(2,14/5,11/5)(39/40)^2&>(5/2,3,5/2)^2,\\
 4(3,4,3)(40/39)^2&<(15/4,17/4,15/4)^2.\nonumber
\end{align}
All factors are positive, so these squared inequalities put the first links
strictly inside their chart intervals.

Suppose there were a first knot failing the chart. The preceding knots lie in
it, so \eqref{eq:ratioineq} places the next ratios strictly inside their
allowed intervals. The accumulated defect through that same step is bounded by
\eqref{eq:E}, so \eqref{eq:barriers} puts its first links strictly inside too.
This contradicts first exit. Entry starts the argument by the same barriers
and ratio tests. Thus the chart and all estimates hold for every $q\ge Q$.
The argument establishes future membership; it does not assume it from a
successful finite entry check.

\subsection{Return to the Frobenius error and the original time scale}
On the chart the derivative of $2e^{u_i/2}$ is at most $17/8$.
Since $\lambda_{\max}(K)<2$, the squared first-link error is at most
$(289/32)E_*^2$. Higher entries occupy disjoint Frobenius coordinates, so
\begin{equation}\label{eq:tailF}
 \norm{Z_q-\Zref(\log q)}_F
 \le\sqrt{\frac{289}{32}E_*^2+\frac{L_*}{Q}+\frac{J_*}{Q^2}}.
\end{equation}
The first-link interpolation in logarithms stays between the two endpoints,
which both lie in the first-link chart.

Changing $q=m+1$ to $m$ costs at most $179/M$. Indeed, $\norm{Z_q}_F<7$
gives scaling cost at most $7/(2m)$. The reference's logarithmic squared-link
rates have absolute value at most 4. Since its first links are $2\sqrt{v_i}$,
$\norm{\Zref'}_F\le2\norm{\Zref}_F<14<175$.
We retain the conservative speed bound 175 used by the certificate.
Multiplication by
$\log((m+1)/m)\le1/m$ bounds the reference time change. Thus the total
cost is at most $(7/2+175)/M<179/M$.

Exact fractions verify
\begin{equation}\label{eq:finalmargin}
 \frac{289}{32}E_*^2+\frac{L_*}{Q}+\frac{J_*}{Q^2}
 <\left(\frac{21}{100}-\frac{179}{M}\right)^2.
\end{equation}
The right-hand square root is positive. Consequently
\eqref{eq:entrypremises} and \eqref{eq:remainders} imply the desired bound
for every $m\ge M$.
This is the conditional soundness statement verified arithmetically by the
small rational checker. The finite range in Section~\ref{sec:computation}
completes Theorem~\ref{thm:main}.

\section{Finite computation and what the checkers verify}\label{sec:computation}
The finite calculation initializes \eqref{eq:initial} exactly, validates each
step by Section~\ref{sec:matrix}, and compares it with the enclosed reference
of Section~\ref{sec:reference}. Every integer $128\le m\le65,536$ is checked;
the saved sample rows are not the coverage argument. The loop counter is
$65,536-128+1=65,409$. Its maximum upper error enclosure is less than
$0.034092558<341/10000<21/100$, attained as an upper-bound maximum at
$m=128$.

The finite output also encloses the tail entry at $Q=65,537$:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule Quantity & Upper bound or center summary & Rational premise\\
\midrule
$e_Q$ & $<0.000113058$ & $1/1000$\\
$s_Q$ & $<0.003718965$ & $1/250$\\
$|c_Q|$ & $<0.00000208919$ & $1/400000$\\
$v_1(\log Q)$ & near $2.029906$ & $[2,21/10]$\\
$v_2(\log Q)$ & near $2.872232$ & $[14/5,29/10]$\\
$v_3(\log Q)$ & near $2.248739$ & $[11/5,23/10]$\\
\bottomrule
\end{tabular}
\end{center}
The reference enclosures include its carried logarithmic radius,
below $5.114\cdot10^{-11}$; the displayed centers alone are not the premises.
The chart computation gives \eqref{eq:remainders}. Combining the sharper saved
entry with the tail formula gives a tail upper bound below $0.204539$.
The coarser rational premises are intentionally sufficient for the unchanged
$21/100$ conclusion.

There are three distinct checking routes. The full driver recomputes the exact
low coefficients, uniform chart, internal controls, direct-map controls, finite
window and ball tail composition. The coarsening checker tests the saved ball
enclosures against the exact scope, chart and rational premises. The
standard-library rational checker then verifies the constants, envelopes,
barriers and \eqref{eq:finalmargin}. It does not prove the finite premises or
the analytic lemmas. A cached-record mode is explicitly labelled and does not
rerun the long finite orbit.

Exact low-order polynomial identities, separate coefficient representations,
invalid-input controls and direct-map tests help detect implementation errors.
They do not substitute for the whole-chart proof or establish correctness of
Arb. A clean run with a fresh pinned arithmetic installation reproduced the
mathematical payload of all six scientific stages. It uses the same source
and participating context, so it is reproduction rather than independent
software verification. The finite trace has no compact formally checked proof
object. The report states this checker-size limitation and the validation used
in compensation.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection{Scope and further directions}
The claim concerns only \eqref{eq:initial}, the reference \eqref{eq:entrance},
the moving gauge \eqref{eq:map}, the Frobenius norm and integer $m\ge128$.
It gives no input-box certificate, arbitrary-link certifier, uniformity in
block size, or cost bound for smaller joins. Such extensions would require
new entry and remainder calculations. The general candidate theory and the
seven earlier publications are unchanged. The present example illustrates a
finite-to-infinite verification mechanism; it does not assert novelty of the
underlying interval algorithms or exhaustively clear priority.

\subsection{Research standard, status and verification}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version 2.6, editorial edition 2 \cite{AIMR}, with the companion writing guide
\cite{WritingGuide}. Theorem~\ref{thm:main} remains a candidate: it has the
written argument and exact/ball computational support, while general analytic
soundness and implementation correspondence have not been formally checked or
critically examined by a qualified human. The adversarial and fresh-context exposition review of Draft 1 and a focused
proof-aware readback of Draft 2 led to the clarifications and reproduction
repairs retained here. Their exact scopes and the affected-edition checks
are recorded in the report. The
accompanying Public Research Assurance Record maps the theorem to its premises,
checks and trusted components. This status is separate from peer review or
repository publication and implies no external accreditation.

\subsection{AI assistance and actual human assessment}
Robert Barritz selected the target and scope, commissioned the checks and
retains responsibility for release and corrections. OpenAI Codex provided
substantive mathematical development, programming, source assessment,
verification work and exposition. No human mathematical examination of this
new result is recorded. The current author's-context readability check is not
an independent exposition audit. Claude (Anthropic) provided adversarial
mathematical review and fresh-context exposition review of Draft 1, followed
by a focused proof-aware readback of Draft 2. The readback is not independent
of the earlier review and is not a fresh-context audit.
Earlier companion reviews do not cover this certificate.

\subsection{Tools and computational resources}
\textbf{Tool and Computational Resource Disclosure.}
The computation uses Python exact fractions and python-flint/FLINT/Arb ball
arithmetic for real and matrix enclosures. The decisive finite loop uses
8192-bit precision. Correct arithmetic-library operations, the stated analytic
bounds and their implementation are trusted; no proof assistant or randomized
predicate supplies the result. Reproduction needs the pinned software, not an
external AI service. Installation may require network access; the mathematical
checks run locally. The report records actual versions, measured resource use
and the full-versus-cached execution distinction.

\subsection{Reproducibility and supporting material}
The accompanying archive \suppname\ contains the exact article and editable
LaTeX, the entry guide \texttt{README.md}, and
\path{report/VERIFICATION_AND_REPRODUCIBILITY_REPORT.md}.
The report identifies the proof record, exact inputs, source-to-claim map,
finite results, full reproduction and quick conditional checks.
\path{assurance/PUBLIC_RESEARCH_ASSURANCE_RECORD.md} gives the matching
claim-status record. Archive hashes establish identity, not mathematical truth.
The paper's essential soundness argument is given above rather than delegated
to implementation code or private conversations.

\subsection{Reuse and declarations}
Original text, code and data are offered under CC0 1.0 Universal. Cited works
and third-party software retain their applicable rights. No journal-specific
declarations are assumed; the support records the applicable disclosures and
omissions without inventing funding, interests or affiliations.

\subsection{Corrections}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the
edition and affected statement. Released editions will be preserved, and
substantive corrections linked to the versions they affect. The author
retains correction responsibility under the process in \cite{AIMR}.

\appendix
\section{Derivation of the low-order identities}\label{app:coefficients}
This appendix expands the coefficient calculation used in
\eqref{eq:ratiofield} and \eqref{eq:forcing}. All identities are exact
polynomial identities in the six chart variables.

\subsection{The quadratic matrix and ratio terms}
Put $C=Z^TZ-ZZ^T$. The first two square-root coefficients are
\[
 P_1=(Z+Z^T)/2,\qquad
 P_2=Z^TZ/2-(Z+Z^T)^2/8.
\]
Since $R_1=Z/2$, the recurrence \eqref{eq:series} gives
\begin{equation}\label{eq:closedR2}
 R_2=\frac{\up(C)-Z^2}{8},\qquad
 B_2=\frac{Z^2}{4}-R_2,\qquad
 Y_2=[R_2,Z]=\frac{[\up(C),Z]}8.
\end{equation}
For the first formula use
$\up(Z^2+(Z^T)^2)=Z^2$; for the last, the $Z^3$ terms in
$R_2Z+R_1ZB_1+ZB_2$ cancel. Also $(R_2)_{ii}=C_{ii}/16$.

For $i<j$, let $d=j-i$, let $p_{ij}$ be its first-link path product, and let
$r_{ij}=Z_{ij}/p_{ij}$. Expanding \eqref{eq:ratiomap} to order two gives
\begin{equation}\label{eq:ratio2bridge}
 (r_{ij}^{+})_2=
 \frac{(Y_2)_{ij}}{p_{ij}}
 +r_{ij}\left(\frac{C_{jj}-C_{ii}}{16}-\frac{d-1}{2}\right).
\end{equation}
The diagonal contribution from $[\up(C),Z]$ cancels the $C$-difference in this
formula. For the chart matrix \eqref{eq:tailcoords}, the needed off-diagonal
entries of $C$ are
\begin{align*}
 C_{12}&=-axy^2-bcxy^2z^2,&
 C_{23}&=ax^2y-byz^2,\\
 C_{34}&=acx^2y^2z+by^2z,&
 C_{13}&=-cxyz^2,\qquad C_{24}=cx^2yz.
\end{align*}
Consequently the three coefficients in \eqref{eq:ratio2bridge} are
\begin{align*}
 F_a&=-a/2+(C_{12}/x-C_{23}/y)/8,\\
 F_b&=-b/2+(C_{23}/y-C_{34}/z)/8,\\
 F_c&=-c+\frac{C_{12}byz+C_{13}z-xC_{24}-axyC_{34}}{8xyz}.
\end{align*}
Substitution gives exactly \eqref{eq:ratiofield}. The divisions are by positive
first links; their cancellation leaves polynomial identities.

Equation \eqref{eq:g} and $(R_2)_{ii}=C_{ii}/16$ similarly give
\begin{equation}\label{eq:g2bridge}
 (g_2)_i=1+(C_{ii}-C_{i+1,i+1})/8.
\end{equation}
The first-link squares contribute $\mathbf1-Kw$. The higher-entry contribution
to the four diagonal entries of $C$ is
$(-U-W,-V,U,V+W)$. Taking consecutive differences divided by eight gives
the forcing vector in \eqref{eq:forcing}.

\subsection{The cubic sources on the bidiagonal face}
Set $a=b=c=0$. The next root and Cholesky coefficients follow from
\[
 P_3=-(P_1P_2+P_2P_1)/2,\qquad
 R_3=\up(P_3-R_1^TR_2-R_2^TR_1).
\]
Direct multiplication using \eqref{eq:closedR2} yields
\[
 R_3=\frac1{32}
 \begin{pmatrix}
 0&2xy^2-x^3&0&2xyz\\
 0&0&2yz^2-y^3-x^2y&0\\
 0&0&0&-z^3-y^2z\\
 0&0&0&0
 \end{pmatrix}.
\]
From $B_3=-R_3-R_1^3+R_1R_2+R_2R_1$ and $R_1Z=ZR_1$ we obtain
$Y_3=[R_3,Z]-Y_2R_1$. Its higher entries are
\[
 (Y_3)_{13}=\frac{xy(x^2+y^2-z^2)}{16},\quad
 (Y_3)_{24}=\frac{yz(-x^2+y^2+z^2)}{16},\quad
 (Y_3)_{14}=0.
\]
On this face both the input higher ratios and their quadratic coefficients
vanish. The scalar and diagonal factors in \eqref{eq:ratiomap} therefore do
not change these cubic terms. Division by the path products proves the
three sources stated in Section~\ref{sec:chart}.

The exact coefficient data are in
\path{certificates/exact_low_coefficients.json}.
The separate polynomial/ball-representation control is
\path{code/validate_components.py}; the compact identities above are checked
by \path{code/check_closed_form_bridge.py}.
Claude's independent symbolic calculation used a different series algorithm
and agreed with the degree-four data. Its exact returned scripts and scope
are retained with the review record; neither agreement nor these internal
controls replace the displayed algebra.

\end{document}